\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,tikz}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The average-case complexity of classical Shellsort: Hibbard and Sedgewick increments},pdfauthor={Obinna Okechukwu},pdfkeywords={Shellsort, average-case analysis, inversions, gap sequences}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\title{The average-case complexity of classical Shellsort:\\ Hibbard and Sedgewick increments}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The average-case comparison complexity of Shellsort has long been unknown for several classical increment sequences. Weiss's experiments (1991) suggested mean counts of order $n^{5/4}$ for several classical increment sequences and $n^{7/6}$ for a Sedgewick sequence. We prove that, for a uniformly random permutation of $n$ distinct keys, Hibbard's increments, Knuth's increments and the increments $2^j+1$ give mean comparison counts of order $n^{5/4}$, while both classical Sedgewick tables give order $n^{7/6}$. These exponents follow from a general theorem for tables formed by evaluating a fixed finite family of rational polynomials of common degree $d\ge1$ at powers of a fixed integer base $b\ge2$, with eventually integral values. If each power from zero through $d$ occurs in the family and the values in every sufficiently late tail have greatest common divisor one, the mean and worst comparison counts have orders $n^{1+1/(2d+2)}$ and $n^{1+1/(d+1)}$. A tail with a common divisor greater than one instead gives orders $n^{3/2}$ and $n^2$. The proof tracks the sets of positions occupied by the smallest keys: their fluctuations control the work of the next pass, and differences of successive sets reveal the movement of individual keys. All numbered results have been formally verified in Lean.
\end{abstract}


\section{Introduction}

Shellsort, introduced by Shell in 1959 \cite{Shell}, sorts an array by a succession of insertion-sort passes at decreasing gaps, ending with gap one. A pass of gap $g$ sorts the elements at positions congruent modulo $g$. Ideally, the larger gaps move keys close to their final positions so that the last passes are inexpensive. Determining the mean work for a prescribed sequence of gaps has long been difficult, even for familiar classical sequences. Weiss's experiments \cite{Weiss} suggested mean comparison exponents $5/4$ for several such sequences and $7/6$ for a Sedgewick sequence. For Hibbard's increments \cite{Hibbard}, Vit\'anyi \cite[Corollary~2 and its discussion]{Vitanyi} recorded the conjectured upper bound $O(n^{5/4})$ and obtained a lower bound of order $n\log n$.

For the worst case, the nonnegative sums of earlier increments govern the possible separations of inversions. Papernov and Stasevich \cite{Papernov} introduced this method, and Pratt \cite{Pratt} determined worst-case orders for nearly geometric sequences with integer common ratios. Sedgewick \cite[Theorem~5]{Sedgewick} used the Frobenius problem to obtain the upper bound $O(n^{4/3})$, which Weiss and Sedgewick \cite{WeissSedgewick} proved sharp for his first quadratic sequence. Incerpi and Sedgewick \cite{Incerpi} constructed other logarithmic-length sequences with subpolynomial excess over linear worst-case cost, and Poonen \cite{Poonen} gave bounds depending on the number of passes. Recent worst-case work includes Zang's Fourier approach \cite[Theorem~3]{Zang} for gaps near rational geometric sequences with nonintegral ratio and Long's optimization of length-dependent tables under a fixed pass budget \cite{LongWorst}. Neither addresses the mean of a prescribed fixed table.

Average-case estimates have also been obtained when there are only a few prescribed passes. See Knuth \cite[\S5.2.1]{Knuth}, Yao \cite{Yao}, and Janson and Knuth \cite{JansonKnuth}. In recent work Long \cite[Theorems~1 and~2]{LongThree} obtains the optimal three-pass mean, of order $n^{3/2}$, and a proof of the remainder conjectured by Janson and Knuth for the two-pass inversion count. Jiang, Li and Vit\'anyi \cite{JLV} showed that the mean number of movements in $p$ passes is at least of order $pn^{1+1/p}$. Vit\'anyi's increment-dependent estimate \cite[Theorem~1]{Vitanyi} recovers this general bound. For logarithmic-length classical tables it does not distinguish the exponents predicted by Weiss. More recently, Long \cite{Long} deduced the $O(n^{4/3})$ average upper bound for Hibbard's table from work of Pang \cite[Lemmas~3.2, 5.3 and 5.4]{PangTradeoff}.

We consider keys of distinct ranks $1,\ldots,n$, initially in a uniformly distributed permutation for mean estimates. A table of increments is specified before the keys are seen. At increment $g$, insertion sort is run on each chain of positions congruent modulo $g$. The table consists of distinct positive increments smaller than $n$, in decreasing order, and includes $1$. Let $A(n)$ and $W(n)$ denote the mean and maximum, respectively, of the number of key comparisons, including the unsuccessful comparisons that stop insertions.

\begin{theorem}\label{thm:classical}
For the following tables, the mean and worst comparison counts have the indicated orders as $n\to\infty$. In each row we take the positive terms of the displayed sequences smaller than $n$, together with $1$; the index $j$ ranges over the positive integers.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Increments & $A(n)$ & $W(n)$\\
\midrule
$2^j-1$ (Hibbard) & $\Theta(n^{5/4})$ & $\Theta(n^{3/2})$\\
$(b^j-1)/(b-1)$, fixed $b\ge2$ integer
 & $\Theta_b(n^{5/4})$ & $\Theta_b(n^{3/2})$\\
$2^j+1$ & $\Theta(n^{5/4})$ & $\Theta(n^{3/2})$\\
$4^j+3\cdot2^{j-1}+1$ & $\Theta(n^{7/6})$ & $\Theta(n^{4/3})$\\
$\begin{gathered}4^j-3\cdot2^j+1,\\9\cdot4^j-9\cdot2^j+1\end{gathered}$
 & $\Theta(n^{7/6})$ & $\Theta(n^{4/3})$\\
\bottomrule
\end{tabular}
\end{center}
The second row includes Knuth's table ($b=3$). The last two rows are Sedgewick's tables \cite[Theorem~5 and p.~171]{Sedgewick}, with initial increments $1,8,23,77,\ldots$ and $1,5,19,41,109,\ldots$. The second is the merged sequence introduced in Section~5 of that paper. The same estimates hold if only successful comparisons are counted.
\end{theorem}

A single theorem explains these exponents for a class of polynomial increment sequences. Its arithmetic hypotheses also identify when a common divisor prevents comparable savings.

\begin{theorem}\label{thm:polynomial}
Let $b\ge2$ be a fixed integer and let $P_1,\ldots,P_\ell$ be a fixed nonempty family of rational polynomials of common degree $d\ge1$, with positive leading coefficients. Suppose $P_\nu(b^j)$ is integral for all sufficiently large $j$ and every $\nu$. Form a table from the union of their tails, including $1$ and allowing fixed finite changes away from $1$.
\begin{enumerate}
\item Suppose each power $x^u$, $0\le u\le d$, has a nonzero coefficient in at least one polynomial, and that the greatest common divisor of the values $P_\nu(b^j)$ over all $\nu$ and $j\ge J$ is one for every sufficiently large $J$. Then
\begin{equation}\label{eq:orders}
 A(n)=\Theta\left(n^{1+1/(2d+2)}\right),\qquad
 W(n)=\Theta\left(n^{1+1/(d+1)}\right).
\end{equation}
\item If the values in some such tail have a common divisor greater than one, then, without the condition on the coefficients,
\[
 A(n)=\Theta(n^{3/2}),\qquad W(n)=\Theta(n^2).
\]
\end{enumerate}
The orders hold also for successful comparisons alone. One may truncate the top of the table at any cutoff between $cn$ and $n$, for fixed $0<c<1$, still omitting increments at least $n$. The constants depend on the fixed family, $b$ and $c$.
\end{theorem}

The theorem concerns the costs of given tables. In contrast, Du and Wan \cite{DuWan} and Pang \cite{PangOptimal} have obtained input-independent tables attaining the optimal order $n\log n$ in expectation on uniform permutations, with $O(\log n)$ increments. Pang's work \cite{PangTradeoff} also uses threshold fluctuations and identifies marked keys through coupled threshold evaluations. We use a covariance identity for successive rank cuts to obtain a lower bound, and an estimate for the simultaneous fluctuations of translated column sums to obtain an upper bound. Both estimates apply to the distribution after the actual preceding passes.

Consider Hibbard's increments and put $Q=2^k$, $m=Q-1$. After the $m$-pass, order at the preceding increment $2m+1$ persists. Its first $R$ multiples reach $R$ successive residues modulo $m$; the distances are at most $3Rm$. Averaging the counts of small keys over these $R$ columns bounds their fluctuations. The mean cost per key at the next pass is bounded by a constant times
\[
 \min\left\{Q,\ \inf_{1\le R\le Q}
       \left(R+\sqrt{\frac{n}{QR}}\right)\right\}.
\]
The two bounds meet at $Q$ of order $n^{1/4}$. The lower bound exploits the same two increments in a different way. All increments used through $m$ move a key by one step around the circle of residues modulo $Q$. Yet the two ordered distances $m$ and $2m+1$ force order at all distances of order $Q^2$ or greater. We show that sufficiently small inversion width compared with $\sqrt n$ makes the destination of a random key nearly independent of its starting position. Thus a prefix that reaches $Q^2$ at most a sufficiently small fixed multiple of $\sqrt n$ must have transported keys through distances of order $Q$ on this circle. This costs order $nQ$ actual successful comparisons.

In Section~\ref{sec:upper} we bound the cost of the next pass using counts of small keys. Section~\ref{sec:lower} follows individual keys and bounds the cost of a prefix from below. Section~\ref{sec:scales} derives the exponents from arithmetic hypotheses on the increments. We verify those hypotheses for polynomial values in Section~\ref{sec:poly}, and then treat the common-divisor case.

All thirteen numbered results in this paper have been verified in
Lean~4 using Mathlib, without additional axioms. The formalization
is publicly available~\cite{ShellsortLean}.

\section{Counts of small keys}\label{sec:upper}

Fix the array length and a prefix of the increment table. For a rank $t$, let $X_t$ be the indicator vector of the initial positions of the $t$ smallest keys, and let $Y_t$ be the corresponding vector after the prefix. A gap pass packs the ones at the beginning of each chain. Consequently $Y_t$ is a deterministic function of $X_t$, and the binary map defined by the prefix preserves both inclusion of sets and their cardinalities. We call these sets the rank cuts. Under a uniform permutation, $X_t$ is a uniform $t$-subset of the positions. The cuts for different $t$ are nested and come from the same permutation.

Write $x_i$ for the rank at position $i$ at the end of the prefix, and let
\[
 F=\sum_{i=1}^n|x_i-i|.
\]
This is the Spearman footrule distance from the sorted permutation \cite{DiaconisGraham}. For a gap $g$, denote by $I_g$ the number of inverted pairs in the residue chains immediately before its insertion pass, and by $C_g$ the number of key comparisons in that pass.

\begin{lemma}\label{lem:cost}
For each pass,
\begin{equation}\label{eq:count}
 \max\{n-g,I_g\}\le C_g\le n-g+I_g,\qquad I_g\le 2F/g,
\end{equation}
where $F$ is taken before the pass. For any prefix,
\begin{equation}\label{eq:foot}
 F=\sum_{t=1}^{n-1}\sum_{i=1}^n
     |Y_t(i)-\one_{\{i\le t\}}|.
\end{equation}
\end{lemma}
\begin{proof}
In a chain, insertion of a key across each preceding, larger key accounts for one successful comparison. One may regard the usual shifting implementation of insertion as a sequence of adjacent exchanges along the gap chain. Each such crossing removes exactly one chain inversion; the number of crossings (equivalently, shifts of larger keys) is therefore $I_g$. Apart from the $g$ first keys of the chains, each insertion makes at least one comparison and at most one unsuccessful comparison. This proves the bounds on $C_g$.

If $i<j$ are inverted positions on the same chain, then
\[
 j-i<(x_i-i)+(j-x_j).
\]
At least one of the two summands exceeds $(j-i)/2$. Charge the pair to a position with this property. A site with positive displacement receives charges only from larger positions, and a site with negative displacement only from smaller ones. On the chain the possible distances are positive multiples of $g$ less than twice the absolute displacement. Thus position $i$ receives at most $2|x_i-i|/g$ charges. Summing gives the second bound in \eqref{eq:count}.

At position $i$ the two indicators in \eqref{eq:foot} differ precisely for the thresholds between $x_i$ and $i$, a total of $|x_i-i|$ thresholds.
\end{proof}

The identity \eqref{eq:foot} counts the changes of membership of each site relative to the sorted array. Counting inverted pairs at every binary cut instead would count an original inverted pair of ranks $a<b$ with multiplicity $b-a$. That multiplicity need not be bounded. The estimate \eqref{eq:count} uses the distance of each endpoint to its own rank and counts each original chain inversion once.

We say that an array is \emph{ordered at distance} $h$ if $x_i<x_{i+h}$ whenever the positions in question exist. We allow the distance zero as a vacuous order constraint. The preservation of order under subsequent passes, used in the classical worst-case estimates \cite{Papernov,Knuth,Sedgewick}, permits the addition of such distances.

\begin{lemma}\label{lem:persistence}
After sorting at gap $h$, every subsequent gap sort preserves order at distance $h$. If an array is ordered at each member of a set of positive distances, then it is ordered at every nonnegative integer combination of these distances.
\end{lemma}
\begin{proof}
It is enough to establish the first assertion for bits in the rank cuts, with ones preceding zeros. Extend a cut to the integer line by ones to the left of the array and zeros to its right. A gap sort on an interval containing the array leaves the appended constant tails intact. On the extended lines of positions, packing is monotone and commutes with translation: these facts follow by counting the ones on every chain, truncating sufficiently far into both constant tails. Packing the extended cut therefore preserves the coordinatewise inequality between it and its translate by $h$. Applying this to every rank cut gives order at distance $h$ for distinct keys. The second assertion follows by successively advancing through the indicated distances, since all intermediate positions lie between the endpoints.
\end{proof}

Suppose the prefix has established order at distance $m$. Index the columns (the residue classes of positions modulo $m$) by $\Z/m\Z$. For a fixed cut $t$ let $N_c$ be the number of ones in column $c$. The fully sorted cut has $N_c^*$ ones in that column, where
\[
 |N_c^*-t/m|\le1.
\]
Both cuts are packed in each column. Their number of differing sites is therefore $\sum_c|N_c-N_c^*|$. We shall bound this quantity using the counts in several columns at once.

\begin{lemma}\label{lem:variance}
Let $S\subset\Z/m\Z$ contain $r\ge1$ distinct residues, and put $U_c=\sum_{v\in S}N_{c+v}$, for each $c\in\Z/m\Z$. Under uniform input,
\begin{equation}\label{eq:variance}
 \left|\E U_c-\frac{rt}{m}\right|\le r,\qquad
 \sum_c\Var(U_c)\le r\min(t,n-t).
\end{equation}
The estimates hold for any fixed prefix.
\end{lemma}
\begin{proof}
We first compare adjacent output expectations by translation. To bound the simultaneous variances, we then reveal the smaller of the low and high input sets; a single replacement changes at most two output memberships, even after all preceding passes.

First, the expected output bits are nonincreasing in position. To verify this without assuming that the intermediate keys are independent, compare the binary inputs of length $n+1$
\[
 (X_1,\ldots,X_n,0)\quad\text{and}\quad
 (1,X_2,\ldots,X_n,X_1),
\]
where $(X_1,\ldots,X_n)$ is the initial cut of weight $t$. The former is coordinatewise at most the latter. Apply the same prefix of increments to both. The final zero in the first input and the initial one in the second remain in place. The rest of the second input has the law of a uniform cut of weight $t$ by exchangeability. Monotonicity gives the asserted order of expectations in adjacent positions.

Write these expectations as $a_1\ge\cdots\ge a_n$ in $[0,1]$. The sequences of indices in any two columns interlace, with the earlier column having at most one extra term. The corresponding sums of the $a_i$ differ by at most $1$, by telescoping the interlacing inequalities (append zeros when necessary). Since the mean over all columns is $t/m$, the individual means differ from $t/m$ by at most one. Summing over the $r$ selected columns proves the first estimate.

For the variance estimate consider the vector $(U_c)_c$. We use monotonicity of chain sorting as in the stochastic-order arguments of Poonen \cite{Poonen} and Long \cite[Lemma~2]{LongExceptional}. Reveal a uniform sample without replacement consisting of the smaller of the two sets of original low and high sites, one site at a time. At any step, conditional on the preceding reveals, compare two possible next choices. Couple their remaining samples by transposing these two sites. This is a bijection between the two conditional sample spaces. The resulting initial low sets either coincide or differ by one replacement.

A cardinality-preserving increasing map sends two sets differing by one replacement to sets differing by at most one replacement: their images both contain the image of their intersection, of size $t-1$. Hence the conditional outputs just coupled differ by moving at most one occupied site to a vacant site. The change of one membership bit affects $r$ translated counts. A replacement makes opposite changes, which cancel in translates containing both sites. The squared Euclidean distance of the two count vectors is at most $2r$. By Jensen's inequality the distance squared between their conditional mean vectors is at most $2r$ as well.

Let $\mathcal F_j$ be the information in the first $j$ reveals, and let $M_j$ be the corresponding conditional mean vector, with $M_0$ the unconditional mean. Conditional on $\mathcal F_{j-1}$, take two independent copies $M_j',M_j''$ of the next conditional mean. Expanding the square gives
\[
 \E(\|M_j-M_{j-1}\|_2^2\mid \mathcal F_{j-1})
 =\tfrac12\E(\|M_j'-M_j''\|_2^2\mid \mathcal F_{j-1})
 \le r .
\]
The bound holds for every reveal history. The mean-zero martingale increments are orthogonal in expectation. At the last reveal $M_j$ is the actual count vector, so summing these bounds over $\min(t,n-t)$ reveals proves the result.
\end{proof}

The bound concerns all translates of $S$. In particular, it does not require the counts of the individual columns to be independent. If order at additional distances relates the count of one column to many of its neighbors, \eqref{eq:variance} controls the resulting averages.

\begin{lemma}\label{lem:propagation}
Suppose the prefix is ordered at $m$, and $r$ distinct residues modulo $m$ have representatives in $[0,Bm]$ that are ordered distances, where $B\ge1$ is an integer. Then
\begin{equation}\label{eq:propagation}
 \frac{\E F}{nm}\le 3+2B+2\sqrt{\frac{n}{mr}}.
\end{equation}
If all $m$ residues have such representatives, there are no inversions at distances at least $Bm$ on any input, and $F\le nBm$.
\end{lemma}
\begin{proof}
Let $s\in[0,Bm]$ be such a representative. Each low site in column $c+s$ at position greater than $s$ forces a low site $s$ positions earlier, in column $c$. At most $\lceil s/m\rceil\le B$ sites in column $c+s$ have positions at most $s$. Thus $N_{c+s}\le N_c+B$. With $S$ denoting the set of represented residues, we obtain
\begin{equation}\label{eq:sandwich}
 \frac1r\sum_{v\in S}N_{c+v}-B\le N_c
 \le \frac1r\sum_{v\in S}N_{c-v}+B.
\end{equation}
For either of the two signs, \eqref{eq:variance} and Cauchy--Schwarz give
\[
 \sum_c\E\left|\frac1r\sum_{v\in S}N_{c\pm v}-\frac{t}{m}\right|
 \le m+\frac1r\sqrt{m r\min(t,n-t)}
 \le m+\sqrt{mn/r}.
\]
Use both sides of \eqref{eq:sandwich} to bound the deviation of $N_c$ from $t/m$, and use $|N_c^*-t/m|\le1$ for the rounding error. This gives an upper bound $3m+2mB+2\sqrt{mn/r}$ on $\sum_c\E|N_c-N_c^*|$. Summing over thresholds in \eqref{eq:foot} yields \eqref{eq:propagation}.

In the full-coverage case, every integer distance at least $Bm$ is one representative plus a nonnegative multiple of $m$. By Lemma~\ref{lem:persistence} every such distance is ordered. For a site $i$, all positions at most $i-Bm$ have smaller rank, and all positions at least $i+Bm$ have larger rank. It follows that $|x_i-i|\le Bm$, giving the footrule bound.
\end{proof}

\section{The movement of a key}\label{sec:lower}

The preceding estimates use a separate cut at each rank. To obtain a lower bound on the work already done, we relate two successive cuts. Let $I_t$ and $J_t$ be the initial and current positions of rank $t$. Then the differences of the membership vectors satisfy
\[
 X_t-X_{t-1}=e_{I_t},\qquad Y_t-Y_{t-1}=e_{J_t},
\]
where $e_i$ is the $i$th coordinate vector. Figure~\ref{fig:cuts} illustrates the identity. It tracks one key through any fixed prefix, despite the dependence of the destinations of all the keys.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.65cm,y=.65cm,font=\small]
  \foreach \i in {1,...,8}{
      \foreach \j in {0,...,3}{
          \draw[black!75] (\i,\j) rectangle ++(1,.75);
      }
  }
  \foreach \i in {2,5,8}{\fill[black!25] (\i+.05,3.05) rectangle ++(.9,.65); \fill[black!25](\i+.05,2.05) rectangle ++(.9,.65);}
  \foreach \i in {1,2,4}{\fill[black!25] (\i+.05,1.05) rectangle ++(.9,.65); \fill[black!25](\i+.05,.05) rectangle ++(.9,.65);}
  \fill[black!75] (6.05,2.05) rectangle ++(.9,.65);
  \fill[black!75] (3.05,.05) rectangle ++(.9,.65);
  \node[anchor=east] at (.8,3.38) {$X_{t-1}$};
  \node[anchor=east] at (.8,2.38) {$X_t$};
  \node[anchor=east] at (.8,1.38) {$Y_{t-1}$};
  \node[anchor=east] at (.8,.38) {$Y_t$};
  \draw[->,thick] (6.5,2) -- (3.5,.75);
  \node[anchor=west] at (9.1,2.38) {$I_t$};
  \node[anchor=west] at (9.1,.38) {$J_t$};
\end{tikzpicture}
\caption{Nested cuts of the same input and output. Gray marks the $t-1$ smallest keys; the dark site locates rank $t$ before and after the passes. The diagram illustrates nested memberships, not a particular increment table.}
\label{fig:cuts}
\end{figure}

Let $P$ be the matrix with $P_{ji}$ equal to the probability that the key originally at site $i$ is now at site $j$. For $0\le t\le n$ define
\[
 Z_t=X_t-\frac{t}{n}\one,\qquad G_t=\E(Y_t Z_t^{\mathsf T}).
\]
In these formulas $\one$ denotes the vector with all entries one. Both the mean of $Z_t$ and its endpoint values $Z_0,Z_n$ vanish.

\begin{lemma}\label{lem:routing}
If each output cut is determined by the corresponding input cut, then
\begin{equation}\label{eq:routing}
 P-\frac{\one\one^{\mathsf T}}{n}
    =\sum_{t=1}^{n-1}\frac{n}{t(n-t)}G_t.
\end{equation}
\end{lemma}
\begin{proof}
Given $X_t$, the previous cut is obtained by deleting a uniformly chosen member of it. Given $X_{t-1}$, the next cut is obtained by adding a uniformly chosen nonmember. Thus
\[
 \E(Z_{t-1}\mid X_t)=\frac{t-1}{t}Z_t,\qquad
 \E(Z_t\mid X_{t-1})=\frac{n-t}{n-t+1}Z_{t-1}.
\]
Since $Y_t$ and $Y_{t-1}$ are functions of $X_t$ and $X_{t-1}$ respectively, expand the product of the differences to obtain
\begin{align*}
 &\E[(Y_t-Y_{t-1})(Z_t-Z_{t-1})^{\mathsf T}]\\
 &=G_t+G_{t-1}
   -\frac{t-1}{t}G_t
   -\frac{n-t}{n-t+1}G_{t-1}
 =\frac{G_t}{t}+\frac{G_{t-1}}{n-t+1}.
\end{align*}
Sum over $t=1,\ldots,n$. The left side is $P-\one\one^{\mathsf T}/n$: every original key occurs once, and $\sum_t(Y_t-Y_{t-1})=\one$. The coefficient of an interior $G_t$ on the right is $1/t+1/(n-t)$.
\end{proof}

If there are no inversions between sufficiently distant positions, most sites of each cut are known without inspecting the permutation. Consequently most rows of its covariance matrix vanish.

\begin{lemma}\label{lem:mixing}
Suppose $n\ge2$ and a prefix leaves no inversion at distance at least $H$ on every input, for an integer $H\ge1$. For a key chosen uniformly at random, independently of the permutation, let $I,J$ be its initial and current positions. Then
\begin{equation}\label{eq:TV}
 \TV(\mathcal L(I,J),U_n\otimes U_n)
    \le\frac{4H}{\sqrt{n-1}},
\end{equation}
where $U_n$ is the uniform distribution on the sites.
\end{lemma}
\begin{proof}
If a high site of cut $t$ lay at $j\le t-H$, all positions at least $j+H$ would have to be high, leaving fewer than $t$ sites for the low keys. Likewise a low site at $j>t+H$ would force more than $t$ low sites. Thus outside at most $2H$ positions the cut has deterministic bits; the corresponding rows of $G_t$ vanish.

For signs $s_i\in\{-1,1\}$, put $\bar s=n^{-1}\sum_i s_i$. The uniform $t$-subset law gives
\begin{equation}\label{eq:sampling}
 \E\left(\sum_i s_i Z_t(i)\right)^2
   =\frac{t(n-t)}{n-1}\frac1n\sum_i(s_i-\bar s)^2
   \le \frac{t(n-t)}{n-1}.
\end{equation}
Indeed, expand the square of the sum of $s_i-\bar s$ over the sampled sites. The inclusion probabilities of a single site and a pair of distinct sites are $t/n$ and $t(t-1)/(n(n-1))$, while the sum over the off-diagonal products is the negative of the sum over the diagonal.

For each row of $G_t$ choose the signs to match its entries. By Cauchy--Schwarz in \eqref{eq:sampling}, using $0\le Y_t(j)\le1$, the row has sum of absolute values at most $\sqrt{t(n-t)/(n-1)}$. Equation~\eqref{eq:routing} gives
\begin{align*}
 \frac1{2n}\sum_{i,j}|P_{ji}-1/n|
 &\le \frac{H}{\sqrt{n-1}}\sum_{t=1}^{n-1}
             \frac{1}{\sqrt{t(n-t)}}\\
 &\le \frac{4H}{\sqrt{n-1}} .
\end{align*}
For the last inequality sum over $t\le n/2$ and use $\sum_{t\le u} t^{-1/2}\le 2\sqrt u$; the other half is symmetric. The joint probability of $(I,J)=(i,j)$ is $P_{ji}/n$, so the left side is the required total variation distance.
\end{proof}

There is a useful difference between order to within $\sqrt n$ and order to within a much smaller scale. For example, let $n$ be even and first sort at gap 2. Sort next at the odd gap $h=2\lceil5\sqrt n\rceil+1$, which is less than $n$ for large $n$. In a given cut the difference of the two parity counts has second moment at most $n$ by \eqref{eq:sampling}. If its absolute value is at most $(h-1)/2$, order at $h$ already holds, since a site $h$ positions later is at least $(h-1)/2$ rows farther down in the other parity. Thus the probability that a cut changes during the second pass is at most $1/25$. A key changes its site in the second pass only if one of its two defining cuts changes. At least a fraction $23/25$ of the keys, on average, retain their original parity. Independent uniform starting and ending sites have equal parities with probability $1/2$. Yet the final array is ordered at both 2 and $h$, hence at every distance at least $h$. This example, using a prefix not required to be decreasing, shows that an estimate from inversion width alone cannot make the total variation in \eqref{eq:TV} small for every constant multiple of $\sqrt n$.

We now regard positions as points of a pseudometric space. It will be possible for far-separated positions in the ordinary array to be close in this space. The distance between a key's initial and current sites is bounded by the sum of its distances traveled in successful comparisons.

\begin{lemma}\label{lem:transport}
Suppose the prefix leaves no inversion at distance at least $H$ on every input. Let $\rho$ be a pseudometric on the positions under which each adjacent gap exchange in the prefix moves either key through distance at most $a$, with $a>0$. Let $A,B$ be two sets of $p$ positions each such that $\rho(i,j)\ge s>0$ for all $i\in A$, $j\in B$. If $T$ is the total number of successful comparisons in the prefix, then
\begin{equation}\label{eq:transport}
 \E T\ge\frac{ns}{2a}
             \left(\frac{p^2}{n^2}-\frac{4H}{\sqrt{n-1}}\right),
 \qquad
 \max T\ge\frac{(p-2H)s}{2a}.
\end{equation}
\end{lemma}
\begin{proof}
In each individual execution let $J(i)$ denote the current position of the key originally at $i$. By the triangle inequality,
\[
 2aT\ge \sum_i\rho(i,J(i)).
\]
For a random key, the event $I\in A$, $J\in B$ has probability at least $p^2/n^2-4H/\sqrt{n-1}$ by Lemma~\ref{lem:mixing}. This proves the expectation bound.

For the maximum consider two inputs having their $p$ smallest keys initially on $A$ and on $B$, respectively. Their final cuts at $p$ coincide off the at most $2H$ possibly nondeterministic sites, and so share at least $p-2H$ low sites. Mark the low sites in both runs, leaving marks in place when two low keys exchange. If a low and a high key exchange, a mark moves by at most $a$. At each common final low site, the two marks reaching it trace back to sites in $A$ and $B$. The sum of the lengths of their paths is at least $s$. Therefore $a$ times the sum of the successful comparisons in the two executions is at least $(p-2H)s$. At least one of the two counts is at least half this bound.
\end{proof}

For subsequent use, fix a positive integer $D$ and an integer $Q$, and assign to position $i$ the point $Di\bmod Q$ on a circle of circumference $Q$. Equip the circle with shortest arc distance. A gap $g$ moves either key by distance at most $a$ if
\begin{equation}\label{eq:arc}
 \min_{z\in\Z}|Dg-zQ|\le a.
\end{equation}
Suppose that $Q\to\infty$ with $Q=o(n)$ and $D$ is fixed. The period of the images of consecutive sites is $Q/\gcd(D,Q)$. In each complete period the images are equally spaced, visiting each point once. Thus each arc $[0,Q/8)$ and $[Q/2,5Q/8)$ contains the images of at least $\lfloor n/16\rfloor$ sites for large $n$. Their pairwise distances are at least $Q/4$. Take $p=\lfloor n/16\rfloor$, $s=Q/4$ in \eqref{eq:transport}. For example, $p/n\ge1/32$ for large $n$; for $H\le10^{-5}\sqrt n$, the total variation term is less than $1/2048$ for large $n$. It follows that for bounded $a$, such a prefix costs $\Omega(nQ)$ successful comparisons on average. The second bound of \eqref{eq:transport} gives the same order in the worst case when $H\le10^{-5}n$.

\section{Residue growth and the comparison orders}\label{sec:scales}

We express the two estimates through arithmetic assumptions on earlier increments. Write $u\asymp v$ when the ratio is bounded above and below by fixed positive constants. An interval of scales $[u,2u)$ is called a dyadic interval.

\begin{proposition}\label{prop:scales}
Fix integers $b\ge2,d\ge1$. Suppose a decreasing table has a bounded number of increments in each dyadic interval. For each increment $g$ above a fixed constant and below a fixed small multiple of $n$, assume there is an ordered distance $m<n$ before its pass, and a power $Q=b^k$, with $g\asymp m\asymp Q^d$, satisfying the following properties with fixed constants $c_1,c_2>0$:
\begin{enumerate}
 \item For every integer $R$ with $1\le R\le Q$, at least $c_1R^d$ distinct residues modulo $m$ have ordered representatives in $[0,c_2Rm]$.
 \item Every residue has an ordered representative in $[0,c_2Qm]$.
\end{enumerate}
Assume also that before the bounded final increments all distances above a fixed constant are ordered. Then the comparison and successful-comparison counts satisfy the upper bounds of \eqref{eq:orders}.

For the lower bounds, assume instead that for every sufficiently large power $Q=b^k$ with $Q^d$ below a fixed small multiple of $n$, some prefix orders all distances at least $c_3Q^{d+1}$ and satisfies \eqref{eq:arc} for every increment in it, with fixed $D,a,c_3>0$. Then the lower bounds of \eqref{eq:orders} hold.
\end{proposition}
\begin{proof}
For the upper bounds, the factor $m/g$ is bounded, so Lemmas~\ref{lem:cost} and \ref{lem:propagation} with $B=\lceil c_2R\rceil$ give the mean successful comparisons per key as
\[
 O\left(R+\sqrt{\frac{n}{Q^d R^d}}\right).
\]
Full coverage gives the deterministic bound $O(Q)$ per key instead. Counting every possible pair in each chain gives the unconditional bound $O(n/Q^d)$ per key. Choose $R$ to be the ceiling of $(n/Q^d)^{1/(d+2)}$ if this is at most $Q$, and use full coverage otherwise. If the balancing value is below one, the first term with $R=1$ suffices; in our range $g<n$ and comparability imply $n/Q^d$ is bounded below by a positive constant. The resulting per-key estimates are
\begin{equation}\label{eq:perkey}
\begin{array}{ll}
\text{mean:} & O\left(\min\{Q,(n/Q^d)^{1/(d+2)}\}\right),\\
\text{worst:} & O\left(\min\{Q,n/Q^d\}\right).
\end{array}
\end{equation}
The crossovers in these two formulas are $Q=n^{1/(2d+2)}$ and $Q=n^{1/(d+1)}$, respectively. For each possible value of $Q$ the number of increments with $g\asymp Q^d$ is bounded, by the dyadic-interval assumption. Below the respective crossover, summing $Q=b^k$ is a geometric sum bounded by a constant times the crossover. Above it, the other bound in each minimum decreases geometrically in $k$, again giving the same order of the sum.

There are only boundedly many increments comparable to $n$, for which the total cost is $O(n)$ by the chain bound. At a bounded final increment the deterministic footrule bound from order at all sufficiently large distances and \eqref{eq:count} also give $O(n)$, with constants. Finally there are $O(\log n)$ passes, and the total unsuccessful comparison count is at most $O(n\log n)$ by \eqref{eq:count}. This quantity is absorbed in both powers of $n$.

For the mean lower bound take the largest power of $b$ such that $c_3Q^{d+1}$ is at most $\delta\sqrt n$, with a fixed sufficiently small $\delta>0$. For large $n$ the scale $Q$ lies in the assumed range, tends to infinity, and is comparable to $n^{1/(2d+2)}$. Applying \eqref{eq:transport} and \eqref{eq:arc} with $H=\lceil c_3Q^{d+1}\rceil$, as in the calculation after Lemma~\ref{lem:transport}, gives $\Omega(nQ)$ successful comparisons in the prefix. For the worst lower bound replace $\delta\sqrt n$ by $\delta n$ and use the second estimate of \eqref{eq:transport}; now $Q\asymp n^{1/(d+1)}$. In both cases $Q=o(n)$, including $d=1$, and every successful comparison in the prefix is charged to the complete execution.
\end{proof}

\subsection{Hibbard's table}

For clarity, the proposition gives both orders for Hibbard without polynomial interpolation. Apart from boundedly many increments near the top, before the pass at $g=2^{k-1}-1$ the gaps $m=2^k-1$ and $2m+1$ have been used. With $Q=2^k$, the ordered distances
\[
 0,\ 2m+1,\ 2(2m+1),\ldots,(R-1)(2m+1)
\]
represent $\min(R,m)$ distinct residues modulo $m$ and are at most $3Rm$. For $R=Q$ they cover all residues. This verifies the upper hypotheses with $d=1$. The same two increments at a fixed scale suffice for bounded final gaps.

For lower bounds end the prefix at the pass with increment $m$. All used increments are $-1$ modulo $Q$, and the ordered representatives from the previous paragraph give order at all distances at least $3Q^2$. The lower hypotheses hold with $D=a=1$, yielding $\Omega(n^{5/4})$ on average and $\Omega(n^{3/2})$ in the worst case. This also explains why upper and lower bound select the same scale for this table: the width decreases to order $\sqrt n$ when $Q$ has order $n^{1/4}$.

\section{Polynomial values of the increments}\label{sec:poly}

To apply Proposition~\ref{prop:scales} more generally, we first exhibit many short nonnegative sums of the increments. We then use a modulus in which the same increments have bounded displacement. Both arguments exploit the powers of $b$ in the polynomial values.

Use the notation of Theorem~\ref{thm:polynomial}, part 1. Starting sufficiently far out, all polynomial values are positive integers, and
\[
 h_{\nu,k}=P_\nu(b^k)\asymp b^{kd}.
\]
Write $Q=b^k$ and form the fixed-length block
\[
 \mathcal B_k=(h_{\nu,k+u}:1\le\nu\le\ell,\ 0\le u\le d).
\]

\begin{lemma}\label{lem:digits}
The greatest common divisor of $\mathcal B_k$ is one for all sufficiently large $k$. There is a fixed positive integer $M$ such that each of $M,MQ,\ldots,MQ^{d-1}$ is an integer combination of $\mathcal B_k$ with coefficients bounded independently of $k$.
\end{lemma}
\begin{proof}
Let $\mathcal S$ denote the shift operator sending a sequence at $k$ to its value at $k+1$. It acts on the sequence $b^{ku}$ by multiplication by $b^u$. Thus each sequence $h_{\nu,k}$ satisfies the monic integer recurrence with characteristic polynomial $\prod_{u=0}^d(z-b^u)$. A divisor common to all entries of $\mathcal B_k$ therefore divides every later term of each sequence. The tail hypothesis forces that divisor to be one.

Choose a positive integer $D_0$ clearing the denominators of the coefficients of every $P_\nu$. For each $0\le v<d$ select a polynomial having nonzero coefficient $p_v$ at $x^v$. Applying all factors except $\mathcal S-b^v$ isolates this power:
\begin{equation}\label{eq:isolate}
 \left[\prod_{\substack{0\le u\le d\\u\ne v}}
               (\mathcal S-b^u)\right]D_0 h_{\nu,k}
 = D_0p_v\prod_{\substack{0\le u\le d\\u\ne v}}(b^v-b^u)\,Q^v .
\end{equation}
The coefficient multiplying $Q^v$ on the right is a nonzero integer, independent of $k$. Take $M$ to be a common positive multiple of the absolute values of these coefficients. Rescaling \eqref{eq:isolate} by a fixed signed integer for each $v$ proves the stated bounded representations.
\end{proof}

The combinations in Lemma~\ref{lem:digits} can have negative coefficients. Order is preserved under addition of positive distances, so we must turn all the needed combinations into nonnegative sums without changing their number of distinct residues.

\begin{lemma}\label{lem:coverage}
Once all the increments of $\mathcal B_k$ have been used, the first two arithmetic hypotheses of Proposition~\ref{prop:scales} hold for $m=h_{1,k}$, with constants independent of $k$.
\end{lemma}
\begin{proof}
For $1\le R\le Q$, form the $R^d$ integers
\[
 y=a_0+a_1Q+\cdots+a_{d-1}Q^{d-1},\qquad 0\le a_v<R .
\]
Their base-$Q$ expansions are distinct. Thus the numbers $My$ are distinct and lie in an interval of length $MQ^d=O(m)$. Each residue modulo $m$ occurs at most a bounded number of times in this interval, giving at least a constant times $R^d$ distinct residues.

By Lemma~\ref{lem:digits}, the numbers $My$ have signed representations in terms of the block, with each coefficient bounded in absolute value by $C_1R$ for some fixed $C_1$. Add $\lceil C_1R\rceil$ to every coefficient in every representation. This adds the same integer to all represented numbers, preserving their distinctness modulo $m$, and makes each coefficient nonnegative. Since the block length is fixed and every member is $O(m)$, the resulting numbers are at most $C_2Rm$ for a fixed constant $C_2$. All are ordered distances by Lemma~\ref{lem:persistence}.

To cover every residue, first work modulo the fixed integer $M$. The residues represented by nonnegative sums of the block form a subgroup: any negative of a represented residue can be obtained by repetition in the finite cyclic group. As the block has greatest common divisor one, this subgroup is the whole group. In a shortest sequence of block additions reaching a prescribed residue, no pair of partial residues can coincide. Consequently every residue modulo $M$ is represented by a nonnegative sum of at most $M-1$ block elements, counting the empty sum for zero.

Given any $0\le z<m$, choose one such sum $u$ congruent to $z$ modulo $M$. Its size is $O(m)$. The signed integer $(z-u)/M$ has absolute value $O(Q^d)$. Expand that absolute value in base $Q$ up to place $d-1$, allowing the quotient at the last place to be any nonnegative integer. Every coefficient is $O(Q)$, including the last quotient because the integer has size $O(Q^d)$. Restore the sign and apply Lemma~\ref{lem:digits}. Together with $u$ this represents $z$ by signed integer combinations of the block with all coefficients $O(Q)$. Translate all these coefficient vectors by a single sufficiently large nonnegative vector, as above. The resulting nonnegative sums represent every residue modulo $m$, now with representatives at most $C_3Qm$. This proves full coverage.
\end{proof}

We verify the hypotheses of Proposition~\ref{prop:scales}. For each sufficiently large increment $g$, choose the first sufficiently large $k$ such that every member of $\mathcal B_k$ exceeds $g$. The block values are comparable to $Q^d$ with constants independent of $k$. The minimum member of $\mathcal B_{k-1}$ is at most $g$, so $Q^d\asymp g$. If $g$ is less than a sufficiently small fixed multiple of $n$, the whole block lies below the truncation cutoff and above $g$. Every entry has therefore been used. Repeated polynomial values cause no difficulty: once a distance is ordered, all nonnegative sums in which it appears, with any multiplicity, are ordered. A fixed block whose minimum is above the bounded exceptional increments establishes order at all distances greater than a fixed constant before those increments. Each polynomial sequence has successive ratio tending to $b^d>1$, so each has a bounded number of increments in a dyadic interval; finite changes and a finite union preserve this property. Hence the upper bounds follow.

For the lower bounds at scale $Q=b^k$, end the prefix at the minimum member of $\mathcal B_k$. If $Q^d$ is below a sufficiently small fixed multiple of $n$, the block lies inside the table. Lemma~\ref{lem:coverage} and full coverage in Lemma~\ref{lem:propagation} give order at all distances at least a constant times $Q^{d+1}$. Every increment $g$ used in the prefix has the form $P_\nu(b^j)$ with $j\ge k-L$, for a fixed integer $L\ge0$: indeed all used increments are at least the block minimum, of order $b^{kd}$, whereas every $P_\nu(b^j)$ is bounded by a fixed constant times $b^{jd}$. Fixed finite exceptions lie below the block for large $k$.

Put $D=D_0 b^L$, with $D_0$ clearing denominators as before. All nonconstant terms in $D P_\nu(b^j)$ are multiples of $Q$, because $b^{L+ju}$ is a multiple of $b^k$ for $u\ge1$ and $j\ge k-L$. Consequently
\begin{equation}\label{eq:congruence}
 Dg\equiv D P_\nu(0)\pmod Q,
\end{equation}
with the right side an integer of uniformly bounded absolute value. This is \eqref{eq:arc} with $a=\max(1,\max_\nu|D P_\nu(0)|)$. Proposition~\ref{prop:scales} proves the matching lower bounds of \eqref{eq:orders}, completing part 1 of Theorem~\ref{thm:polynomial}.

\subsection{The classical tables}

The linear examples satisfy the hypotheses with $d=1$. For the repunit sequence, if $h=(b^j-1)/(b-1)$, the next term is $bh+1$; for $h=2^j+1$, the next term is $2h-1$. Thus consecutive terms are relatively prime. The constant and linear coefficients are both nonzero.

For the first Sedgewick table the polynomial is $x^2+3x/2+1$ at $x=2^j$. The second is the union of the two sequences from $x^2-3x+1$ and $9x^2-9x+1$. Here all powers from zero through two have nonzero coefficients. Applying the operator $(\mathcal S-2)(\mathcal S-4)$ annihilates the nonconstant terms and leaves the constant $3$ in each sequence. A divisor common to any tail divides $3$. But the terms of the first Sedgewick sequence are congruent to $2$ modulo $3$, and each term of the component $9x^2-9x+1$ of the second table is congruent to $1$ modulo $3$. Both unions therefore have greatest common divisor one on every sufficiently late tail. Apply part 1 with $d=2$; this proves all the entries of Theorem~\ref{thm:classical}. In the first component of the second table, the term with index one is negative and is omitted under the positive-increment convention.

\section{Tails with a common divisor}\label{sec:gcd}

For the upper bound we need only the order left by the preceding pass. For the lower bound, all sufficiently large increments preserve every residue-class count, so the remaining bounded increments must remove the discrepancy from sorted order.

The assumption about the coefficients is not needed for a common-divisor tail. Suppose $q>1$ divides every sufficiently large increment. The union of the polynomial tails still has a bounded number of increments in each dyadic interval. Successive positive increments have bounded ratio for large increments: any one polynomial tail crosses each sufficiently large scale with bounded overshoot, including the top cutoff, and adding other increments cannot increase that ratio. The remaining ratios in the fixed bottom segment are bounded constants as well.

For an increment $g$ other than the first, take $m$ to be the preceding increment. In Lemma~\ref{lem:propagation} use only the representative zero, so $r=1$, $B=1$, and $m\asymp g$. By \eqref{eq:count},
\[
 \E I_g=O\bigl(n(1+\sqrt{n/g})\bigr).
\]
The first increment has order $n$ and costs $O(n)$ by the bound from chain lengths. Summing over dyadic intervals gives $O(n^{3/2})$, absorbing the $O(n\log n)$ unsuccessful comparisons. The corresponding worst bound $O(n^2)$ follows by summing the individual bounds $O(n^2/g)$.

For the lower bounds, choose a fixed residue class $A$ of positions modulo $q$ and put $m=|A|\asymp n$. Stop the execution immediately before the first increment not divisible by $q$. Such an increment exists since $1$ is in the table. Every remaining increment is bounded by a fixed constant $G$ independent of $n$. At a cut $t$, the count $Z$ of low keys in $A$ is still its initial count, whereas the sorted count $z$ in this class satisfies $|z-t/q|\le1$. Hence the remaining footrule distance from sorted order is at least
\begin{equation}\label{eq:gcdfoot}
 \sum_{t=1}^{n-1}|Z_t-z_t|.
\end{equation}
Indeed each summand is at most the membership discrepancy of the two cuts on $A$, and \eqref{eq:foot} sums the discrepancies over all sites. Every remaining adjacent exchange moves two keys by at most $G$ positions each, reducing the footrule by at most $2G$. The number of remaining successful comparisons is therefore at least \eqref{eq:gcdfoot} divided by $2G$.

For a worst-case input put the $m$ smallest keys on $A$. At thresholds between $m/3$ and $2m/3$, the count is $Z_t=t$, while $z_t=t/q+O(1)$. There are order $n$ such thresholds, each with discrepancy of order $n$. This gives the lower bound $\Omega(n^2)$.

For the mean bound fix $n/3\le t\le2n/3$. Generate a uniform $t$-subset by taking a uniform ordering of the positions and pairing the first $2\min(t,n-t)$ of them in consecutive pairs. Independently choose one member of each pair to be low. Declare all unpaired positions high when $t\le n/2$, and low otherwise. The result is invariant under every permutation of the positions and has cardinality exactly $t$, so it is a uniform $t$-subset.

Let $K$ denote the number of pairs crossing the boundary of $A$. Each pair consists of two uniformly chosen distinct sites, and thus
\[
 \E K=\min(t,n-t)\frac{2m(n-m)}{n(n-1)}=\Theta(n).
\]
Conditional on the pairs, $Z-z$ is a constant plus half the sum $S_K$ of $K$ independent signs, each equally likely to be $1$ or $-1$. Adding a constant to a symmetric random variable cannot decrease its mean absolute value, by averaging the triangle inequality at its two opposite values. When $k\ge1$ the sign sum $S_k$ satisfies
\[
 \E S_k^2=k,\qquad \E S_k^4=3k^2-2k,\qquad
 (\E S_k^2)^3\le (\E|S_k|)^2\E S_k^4 .
\]
The first two identities follow by expansion and independence, and the inequality is H\"older's inequality (or two applications of Cauchy--Schwarz). Thus $\E|S_k|\ge\sqrt{k/3}$, which also holds for $k=0$. Averaging over pairs gives
\[
 \E|Z-z|\ge\frac{1}{2\sqrt3}\E\sqrt K
 \ge\frac{\E K}{2\sqrt{3n}}=\Omega(\sqrt n),
\]
since $K\le n$. There are order $n$ central thresholds. Their contributions to \eqref{eq:gcdfoot} force $\Omega(n^{3/2})$ mean successful comparisons, proving part 2. The mean lower bound is an instance of a known residue-class obstruction. Yu \cite{Yu} studied the optimal mean over eventually periodic catalogues of permitted gaps; Long \cite[Theorem~1 and Proposition~3]{LongExceptional} proved a stronger coefficient lower bound for every table with fixed exceptional gaps outside a common divisor. That result already implies the mean lower bound here by allowing all multiples of $q$ together with the finitely many exceptional gaps. We have given a direct proof of the order bound for our prescribed sparse tables, along with their matching upper and worst-case bounds.

\section{Local coprimality beyond polynomial tables}

The upper estimate uses less than the polynomial description of the increments. Coprime preceding increments in a bounded interval of multiplicative scales suffice for the exponent $5/4$, without requiring that any two of those increments be relatively prime.

\begin{corollary}\label{cor:local}
Consider decreasing tables with a uniformly bounded number of increments in any dyadic interval. Suppose there are fixed constants $K>1$ and $\gamma>0$ such that, before every increment $g\le\gamma n$, the preceding increments in $(g,Kg]$ have greatest common divisor one. Then $A(n)=O(n^{5/4})$ and $W(n)=O(n^{3/2})$.
\end{corollary}
\begin{proof}
Take one of the specified earlier increments as $m$, so $m\asymp g$. Starting at residue zero modulo $m$, form the residues reachable using at most $R$ summands from those increments. Until the reachable set is the whole cyclic group, each extra step adds at least one residue: otherwise the set is closed under addition by the generators, which generate the full group by the greatest common divisor condition. Thus at least $\min(R+1,m)$ residues have ordered representatives of size at most $RKg$, and all are reached by $m$ steps. By Lemmas~\ref{lem:cost} and \ref{lem:propagation}, the mean cost per key at gap $g$ is bounded by
\[
 O\left(\min\left\{g,\ \inf_{1\le R\le m}
              \left(R+\sqrt{\frac{n}{gR}}\right)\right\}\right),
\]
with the deterministic bound $O(g)$ from full coverage. Choosing $R$ as in Proposition~\ref{prop:scales} and summing by dyadic scale gives $O(n^{5/4})$. Worst-case cost per key is $O(\min\{g,n/g\})$, giving $O(n^{3/2})$. The finitely many top-scale passes have $O(n)$ cost in total, and the unsuccessful comparisons cost $O(n\log n)$.
\end{proof}

The condition in Corollary~\ref{cor:local} asks for a bounded number of preceding increments at each scale that together generate every residue. The polynomial argument in Section~\ref{sec:poly} gives faster growth, of order $R^d$ rather than $R$, and its bounded-displacement residues supply the matching lower bounds. Neither result determines the worst-case minimum over all increment sequences: for instance Pratt's table of all products of powers of two and three has an unbounded number of increments in some dyadic intervals, and is outside the scope of the scale estimates.


\begin{thebibliography}{99}

\bibitem{DiaconisGraham}
P. Diaconis and R. L. Graham,
\emph{Spearman's footrule as a measure of disarray},
J. Roy. Statist. Soc. Ser. B \textbf{39} (1977), 262--268.
\href{https://doi.org/10.1111/j.2517-6161.1977.tb01624.x}{doi:10.1111/j.2517-6161.1977.tb01624.x}.

\bibitem{DuWan}
C. Du and Z. Wan,
\emph{Shellsort with $O(n\log n)$ average-case complexity},
preprint, 2026, \href{https://arxiv.org/abs/2611.27671}{arXiv:2611.27671}.

\bibitem{Hibbard}
T. N. Hibbard,
\emph{An empirical study of minimal storage sorting},
Commun. ACM \textbf{6} (1963), 206--213.
\href{https://doi.org/10.1145/366552.366557}{doi:10.1145/366552.366557}.

\bibitem{Incerpi}
J. Incerpi and R. Sedgewick,
\emph{Improved upper bounds on Shellsort},
J. Comput. System Sci. \textbf{31} (1985), 210--224.

\bibitem{JansonKnuth}
S. Janson and D. E. Knuth,
\emph{Shellsort with three increments},
Random Structures Algorithms \textbf{10} (1997), 125--142.
\href{https://arxiv.org/abs/cs/9608105}{arXiv:cs/9608105}.

\bibitem{JLV}
T. Jiang, M. Li and P. M. B. Vit\'anyi,
\emph{A lower bound on the average-case complexity of Shellsort},
J. ACM \textbf{47} (2000), 905--911.
\href{https://arxiv.org/abs/cs/9906008}{arXiv:cs/9906008}.

\bibitem{Knuth}
D. E. Knuth,
\emph{The Art of Computer Programming, Vol.~3: Sorting and Searching},
2nd ed., Addison-Wesley, Reading, MA, 1998.

\bibitem{Long}
C. D. Long,
\emph{Hibbard's mean comparison count},
public research note, 7 December 2026,
\href{https://github.com/long-mathematics/shellsort-conjectures/blob/main/directions/hibbard.txt}{shellsort-conjectures, directions/hibbard.txt}.

\bibitem{LongExceptional}
C. D. Long,
\emph{Sharp coefficients for Shellsort with exceptional gaps},
preprint, 8 December 2026,
\href{https://hexagonmath.org/2612.00780v1}{Hexagon:2612.00780v1}.

\bibitem{LongThree}
C. D. Long,
\emph{The optimal average cost of three-pass Shellsort},
preprint, 8 December 2026,
\href{https://hexagonmath.org/2612.00781v1}{Hexagon:2612.00781v1}.

\bibitem{LongWorst}
C. D. Long,
\emph{Worst-case Shellsort with a fixed pass budget},
preprint, 8 December 2026,
\href{https://hexagonmath.org/2612.00783v1}{Hexagon:2612.00783v1}.

\bibitem{PangTradeoff}
W. Pang,
\emph{Average-case Shellsort: pass--comparison tradeoffs and deterministic construction},
preprint, 2026,
\href{https://arxiv.org/abs/2612.04763v1}{arXiv:2612.04763v1}.

\bibitem{PangOptimal}
W. Pang,
\emph{Classical Shellsort with optimal expected comparisons},
preprint, 2026,
\href{https://arxiv.org/abs/2612.17925v1}{arXiv:2612.17925v1}.

\bibitem{Papernov}
A. A. Papernov and G. V. Stasevich,
\emph{A method of information sorting in computer memories},
Problems Inform. Transmission \textbf{1} (1965), 63--75.

\bibitem{Poonen}
B. Poonen,
\emph{The worst case in Shellsort and related algorithms},
J. Algorithms \textbf{15} (1993), 101--124.

\bibitem{Pratt}
V. R. Pratt,
\emph{Shellsort and Sorting Networks},
Ph.D. thesis, Stanford University, 1972.

\bibitem{Sedgewick}
R. Sedgewick,
\emph{A new upper bound for Shellsort},
J. Algorithms \textbf{7} (1986), 159--173.
\href{https://sedgewick.io/wp-content/themes/sedgewick/papers/1986Shellsort.pdf}{Author's copy}.

\bibitem{Shell}
D. L. Shell,
\emph{A high-speed sorting procedure},
Commun. ACM \textbf{2} (1959), 30--32.

\bibitem{Vitanyi}
P. M. B. Vit\'anyi,
\emph{On the average-case complexity of Shellsort},
Random Structures Algorithms \textbf{52} (2018), 354--363.
\href{https://doi.org/10.1002/rsa.20737}{doi:10.1002/rsa.20737}.
\href{https://arxiv.org/abs/1501.06461v4}{arXiv:1501.06461v4}.

\bibitem{Weiss}
M. A. Weiss,
\emph{Empirical study of the expected running time of Shellsort},
Comput. J. \textbf{34} (1991), 88--91.
\href{https://doi.org/10.1093/comjnl/34.1.88}{doi:10.1093/comjnl/34.1.88}.

\bibitem{WeissSedgewick}
M. A. Weiss and R. Sedgewick,
\emph{Tight lower bounds for Shellsort},
J. Algorithms \textbf{11} (1990), 242--251.
\href{https://doi.org/10.1016/0196-6774(90)90005-Y}{doi:10.1016/0196-6774(90)90005-Y}.

\bibitem{Yao}
A. C. C. Yao,
\emph{An analysis of $(h,k,1)$-Shellsort},
J. Algorithms \textbf{1} (1980), 14--50.
\href{https://doi.org/10.1016/0196-6774(80)90003-6}{doi:10.1016/0196-6774(80)90003-6}.

\bibitem{Yu}
M. Yu,
\emph{Spectral contraction for Shellsort with restricted gaps},
preprint, 2026,
\href{https://arxiv.org/abs/2612.04444v1}{arXiv:2612.04444v1}.

\bibitem{Zang}
Z. Zang,
\emph{Improved lower bounds of the time complexity of Shellsort},
preprint, 2026,
\href{https://arxiv.org/abs/2607.08997v1}{arXiv:2607.08997v1}.

\bibitem{ShellsortLean}
O.~Okechukwu,
\emph{Lean formalization of the average-case complexity of classical Shellsort},
2027.
\href{https://github.com/obinnaokechukwu/math-results/tree/f289486461020e26aa5be55f5c2f00215fd0eeae/results/shellsort-average}{GitHub proof sources}.

\end{thebibliography}
\end{document}